\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[margin=25mm,footskip=12mm]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{HTML}{15566A}
\usepackage[unicode,colorlinks=true,linkcolor=black,urlcolor=linkink]{hyperref}
\hypersetup{pdftitle={A 111-Word Counterexample to Sch\"utzenberger\textquoteright s Factorization Conjecture},
  pdfauthor={Siyuan Li}}
\newcommand{\project}{https://github.com/SatoriYoukai/schutzenberger-counterexample}
\newcommand{\rev}{23a117132fbbf41099a13ebc510beecc0a87f773}
\newcommand{\source}[2]{\href{\project/blob/\rev/#1}{#2}}
\newcommand{\supp}{\operatorname{supp}}
\begin{document}
\begin{center}
{\Large\bfseries A 111-Word Counterexample to\\[2pt]
Sch\"utzenberger's Factorization Conjecture\par}
\medskip
{\large Siyuan Li\par}
\end{center}

\textbf{Abstract.}
We disprove Sch\"utzenberger's factorization conjecture by constructing
a finite maximal binary code with 111 words and maximum word length~15. Its code polynomial admits a signed integer factorization in
which the left factor has coefficient \(-1\) at \(aaba\). We rule out every
positive factorization by comparing the variable positions in the longest
words with the degrees of two polynomials irreducible modulo~3.
We prove unique decodability and maximality directly. All polynomial
calculations can be checked by hand.

\section{The codewords and the theorem}
Let \(A=\{a,b\}\) and let \(A^*\) be the set of all words, including
the empty word \(1\). For a set \(C\) of nonempty words, \(C^*\) consists
of all finite concatenations of words in \(C\). We call \(C\) a \emph{code}
if every word in \(C^*\) has a unique such decomposition. A code is
\emph{maximal} if no code over \(A\) properly contains it.

Identify a finite set of words with its characteristic polynomial in
\(\mathbb Z\langle a,b\rangle\), so \(A=a+b\). Multiplication is
concatenation, with multiplicities counted over the integers. Put
\[
 \begin{aligned}
 f&=baa,& g&=bab,& h&=ab,& k&=bb,\\
 M&=f+g,& B&=M+h+k,& E&=M(k+g)+fh .
 \end{aligned}
\]
Define
\begin{equation}\label{eq:words}
 \begin{aligned}
 D&=(B^2-E)+BE,\qquad D_0=D-h(k+g),\\
 J&=1+h+k+ba+ba(f+E),\\
 C&=D+aa\big[J+M\big(bD_0+f(f+E)\big)\big].
 \end{aligned}
\end{equation}
The subtractions here are set differences. Indeed, \(B\) is a prefix
code, so concatenations of \(B\)-blocks are unambiguous. The sets \(E\)
and \(h(k+g)\) are disjoint subsets of \(B^2\), whereas \(BE\) consists
of three-block words. Thus \(D,D_0\) are sets, and \(C\) has
nonnegative coefficients and no constant term. We prove in Section~3
that no word occurs twice. The appendix lists the words.

\textbf{Theorem.}
The set \(C\) in \eqref{eq:words} is a finite maximal code. No finite sets \(P,T\subseteq A^*\) satisfy
\[
                          1-C=P(1-A)T.
\]
This gives a binary counterexample to Sch\"utzenberger's factorization
conjecture (De Felice, \S2.2, Conjecture~2.1).

An identity of this form is called a \emph{positive factorization}. For a code,
it is equivalent to bijectivity of the concatenation map
\[
        T\times C^*\times P\longrightarrow A^*,\qquad
        (s,x,p)\longmapsto sxp .
\]
Indeed, the bijection says that \((1-A)^{-1}=T(1-C)^{-1}P\) in
noncommutative formal power series, since unique decoding gives
\(C^*=(1-C)^{-1}\). Either condition forces \(1\in P\cap T\), so
both factors are invertible as series. Inversion gives the equivalence.

\newpage
\section{A signed integer factorization}
Set
\[
 H=1-A,\quad R=1+a+b+ba,\quad S=1+B+E,\quad
 Q=R-aaba+aaba\, A b R .
\]
Since \(RH=1-aa-B\) and \((1-B)S=1-D\), we have \(1-RHS=D+aa S\).
Substitute the expression for \(Q\) and use \(ba\, A=M\) to obtain
\[
 \begin{aligned}
 1-QHS
 &=D+aa S+aaba\, H S-aaba\, A b(1-D-aa S)\\
 &=D+aa\big[S+ba S-M S-M b+M b(D+aa S)\big].
 \end{aligned}
\]
The identities \(ba\,g=gh\), \(ba(h+k)=M b\) and \(E=M(k+g)+fh\) give
\[
 S+ba S-M S-M b=J-M(f+E).
\]
Also \(b\,aa=f\) and \(bh=g\), so
\[
 b(D+aa S)-(f+E)=bD_0+f(f+E).
\]
Combining these three displays and using \eqref{eq:words} gives
\begin{equation}\label{eq:signed}
                            1-C=Q H S .
\end{equation}
The coefficient of \(aaba\) in \(Q\) is \(-1\). This leaves open
the possibility of a different factorization with positive factors.

\section{Unique decodability and maximality}
Give each letter weight \(1/2\) and multiply weights under concatenation,
so a word \(w\) has weight \(2^{-|w|}\). Evaluating \eqref{eq:signed}
at \(a=b=1/2\) shows that the total weight in \eqref{eq:words}, counted
with multiplicity, is one. Give each occurrence of a codeword its own
label with the same weight. Let \(\pi\) send strings of labels to the
words they spell over \(A\).

Suppose \(\pi(u)=\pi(v)\) for distinct label strings \(u,v\).
Then \(uv\) and \(vu\) have the same length and image, yet they differ.
Indeed, equality would make the shorter of \(u,v\) a prefix of the
longer. Every label spells a nonempty word, so equal image lengths
would force \(u=v\).

Order the labels and choose for each image the lexicographically first
among its shortest representatives. No chosen representative contains
the lexicographically larger of \(uv,vu\) as a block, since replacing
it would give an earlier representative of the same length.

Let this forbidden block have length \(\ell\) in labels and weight \(p>0\).
Draw labels independently with probabilities equal to their weights.
Checking just the disjoint blocks of length \(\ell\) starting at the
beginning bounds the total weight of chosen representatives of length
\(n\) by \((1-p)^{\lfloor n/\ell\rfloor}\). Summing over \(n\) shows
that all distinct images together have finite weight.

Since \(Q,S\) have constant term one, \eqref{eq:signed} gives the formal series identity
\[
                A^*=S(1-C)^{-1}Q=S\left(\sum_{i\ge0} C^i\right)Q .
\]
Every word has coefficient one on the left. Even with cancellation on
the right, each word must therefore be a concatenation of a word in
\(\supp S\), an image of \(\pi\), and a word in \(\supp Q\), in that
order. Both supports are finite, so all words together would have
finite weight. This is impossible, since the words of each length
have total weight one.

Thus \(\pi\) is injective. In particular, \eqref{eq:words} has no
repetitions and \(C\) is uniquely decodable. Counting in \eqref{eq:words}
gives \(|D|=31\), \(|D_0|=29\), \(|J|=10\), and hence
\[
                  |C|=31+10+2(29+6)=111.
\]
If adjoining one new word still gave a code, the enlarged finite code
would have total weight \(t>1\). Let \(m\) be its maximum word length.
All concatenations of \(n\) codewords are distinct and have length
at most \(mn\), so their total weight satisfies \(t^n\le mn+1\).
This fails for large \(n\). Any strictly larger code would permit
such a one-word extension, proving maximality.

\section{Possible cuts in the longest words}
Write a subscript for the homogeneous part of a given length.
From \eqref{eq:signed} we obtain
\[
   Q_8=aaba\, A bba,\qquad S_6=ba\, A bab,\qquad
   C_{15}=Q_8 A S_6=aaba\, A bba\, A ba\, A bab.
\]
These are the highest nonzero parts of the three polynomials.
The cuts at prescribed lengths are unique, so the top product
cannot cancel. Only positions \(5,9,12\), numbered from the left
starting at one, vary among the words of length~15.

Suppose \(1-C=P H T\) is a positive factorization. Both \(P\)
and \(T\) contain the empty word. Write \(i,j\) for their respective
maximum lengths. The same argument at the top degree gives
\[
                i+1+j=15,\qquad C_{15}=P_i A T_j .
\]
The letter at position \(i+1\) can therefore be replaced freely, so
\begin{equation}\label{eq:cuts}
                             i\in\{4,8,11\}.
\end{equation}

\section{Length projection rules out all three cuts}
Let \(\lambda\) send \(a,b\) to the same commuting variable \(t\).
Collecting terms by length gives
\[
 \begin{aligned}
 q(t)&=\lambda(Q)=1+2t+t^2-t^4+2t^6+4t^7+2t^8,\\
 \lambda(S)&=1+2t^2+2t^3+3t^5+2t^6=(1+t)e(t),\\
 e(t)&=1-t+3t^2-t^3+t^4+2t^5.
 \end{aligned}
\]
Projecting \eqref{eq:signed} and the assumed positive factorization
and cancelling \(1-2t\) yields
\begin{equation}\label{eq:projection}
                      \lambda(P)\lambda(T)=q(t)(1+t)e(t).
\end{equation}

We show that \(q,e\) are irreducible in \(\mathbb Q[t]\). Both are
primitive integer polynomials with leading coefficient two, so it
suffices to prove irreducibility modulo~3. Indeed, a nontrivial
rational factorization would give an integral one after clearing
denominators and taking primitive parts. The product of primitive
polynomials is primitive because reduction modulo any prime leaves
a product of two nonzero polynomials. Neither factor could drop
in degree modulo~3, since their leading coefficients multiply to two.

\newpage
\subsection*{A certificate of irreducibility modulo 3}
In \(\mathbb F_3[t]\) we write coefficients in ascending order of degree.
For example, \(21021\) denotes \(2+t+2t^3+t^4\).
For each of \(F=\overline e=120212\) and \(F=\overline q=121020212\),
start with \(r_0=t\). Each row of the table satisfies
\[
 r_d\equiv r_{d-1}^3\pmod F,\qquad u_d(r_d-t)+v_dF=1 .
\]
The entries can be checked by cubing and taking remainders, then
multiplying and adding the indicated polynomials.

\begin{center}
\begin{tabular}{@{}crlll@{}}
\toprule
\(F\) & \(d\) & \(r_d\) & \(u_d\) & \(v_d\) \\
\midrule
\(\overline e\) & 1 & 0001 & 21021 & 101 \\
\(\overline e\) & 2 & 11102 & 00222 & 1121 \\
\(\overline q\) & 1 & 0001 & 22121021 & 101 \\
\(\overline q\) & 2 & 1001222 & 0102101 & 10012 \\
\(\overline q\) & 3 & 1121221 & 20020012 & 222212 \\
\(\overline q\) & 4 & 201021 & 12200212 & 22012 \\
\bottomrule
\end{tabular}
\end{center}

If \(F\) were reducible, it would have an irreducible factor of degree
\(d\le\lfloor\deg F/2\rfloor\). The quotient of \(\mathbb F_3[t]\) by the ideal it generates is a field with \(3^d\) elements. Every element \(x\) satisfies \(x^{3^d}=x\),
since multiplication by a nonzero \(x\) permutes the nonzero elements.
Thus the factor divides \(t^{3^d}-t\), hence also \(r_d-t\).
This contradicts the identity in row \(d\), proving irreducibility.

The nonnegative coefficients of \(P\) ensure that
\(\deg\lambda(P)=i\). By unique factorization in \eqref{eq:projection},
\(i\) is a subset sum of \(1,5,8\). The only such sum allowed by
\eqref{eq:cuts} is \(8\). Consequently \(\lambda(P)\) is a constant
multiple of \(q\). Both have constant term one, so \(\lambda(P)=q\).
The coefficient of \(t^4\) is then negative, a contradiction.
This proves the theorem.\hfill\(\square\)

\section*{Reference and supporting materials}
\textbf{Reference.} C. De Felice,
\href{https://doi.org/10.1051/ita:2005040}{On a complete set of operations for factorizing codes},
RAIRO Theor. Inform. Appl. 40 (2006), 29--52, \S2.2, p.~32.

\textbf{Verification materials.}
The \source{README.md}{project guide} links to the
\source{words.txt}{word list} and the \source{proof/N3B_check.py}{Python check}
of the expansions, code property, Kraft sum and six certificate rows.
The \source{lean/Schutzenberger/Witness.lean}{Lean 4 witness} lists the same words, encoding \(a\) as \texttt{false} and \(b\) as \texttt{true}. The \source{lean/Schutzenberger.lean}{Lean theorems}
\texttt{code\_finite\_maximal} and \texttt{no\_bijection} establish
the conclusions by a different route, using
\source{lean/Schutzenberger/Unique.lean}{Sardinas--Patterson residuals},
a \source{lean/Schutzenberger/Maximal.lean}{completion automaton}
and a \source{lean/Schutzenberger/Obstruction.lean}{local obstruction}.

\textbf{Contribution and verification.} Siyuan Li organized the project and maintains its public materials. AI agents produced the construction and proof. The project includes a Lean formalization and a separate executable check of the word list and polynomial identities. AI also assisted with preparation of this edition. Review to date was internal. No priority claim is made.

The text is primarily AI-generated. The mathematical content has not yet undergone independent human review.

\href{\project/tree/\rev}{Public project materials, revision \texttt{23a117132f}.}
\newpage
\normalsize
\section*{Appendix. The 111 words}
This is the expansion of \eqref{eq:words}, grouped by length and ordered lexicographically within each group. The proof uses only the grouped formula.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}r@{\quad}llll@{}}
\toprule
\multicolumn{1}{@{}l}{Length} & \multicolumn{4}{l}{Codewords}\\
\midrule
2 & \texttt{aa} &  &  &  \\
\addlinespace[2pt]
4 & \texttt{aaab} & \texttt{aaba} & \texttt{aabb} & \texttt{abab} \\
 & \texttt{abbb} & \texttt{bbab} & \texttt{bbbb} &  \\
\addlinespace[2pt]
5 & \texttt{abbaa} & \texttt{abbab} & \texttt{babab} & \texttt{bbbaa} \\
 & \texttt{bbbab} &  &  &  \\
\addlinespace[2pt]
6 & \texttt{baabaa} & \texttt{babbaa} &  &  \\
\addlinespace[2pt]
7 & \texttt{aababaa} & \texttt{abbaaab} & \texttt{abbaabb} & \texttt{abbabbb} \\
 & \texttt{bbbaaab} & \texttt{bbbaabb} & \texttt{bbbabbb} &  \\
\addlinespace[2pt]
8 & \texttt{abbaabab} & \texttt{abbabbab} & \texttt{baabaaab} & \texttt{baabaabb} \\
 & \texttt{baababbb} & \texttt{babbaaab} & \texttt{babbaabb} & \texttt{babbabbb} \\
 & \texttt{bbbaabab} & \texttt{bbbabbab} &  &  \\
\addlinespace[2pt]
9 & \texttt{aababaaab} & \texttt{aababaabb} & \texttt{aabababbb} & \texttt{baabaabab} \\
 & \texttt{baababbab} & \texttt{babbaabab} & \texttt{babbabbab} &  \\
\addlinespace[2pt]
10 & \texttt{aabaababab} & \texttt{aabaabbbab} & \texttt{aabaabbbbb} & \texttt{aababaabab} \\
 & \texttt{aabababbab} & \texttt{aababbabab} & \texttt{aababbbbab} & \texttt{aababbbbbb} \\
\addlinespace[2pt]
11 & \texttt{aabaabaabaa} & \texttt{aabaababbaa} & \texttt{aabaabbabab} & \texttt{aabaabbbbaa} \\
 & \texttt{aabaabbbbab} & \texttt{aababbaabaa} & \texttt{aababbabbaa} & \texttt{aababbbabab} \\
 & \texttt{aababbbbbaa} & \texttt{aababbbbbab} &  &  \\
\addlinespace[2pt]
12 & \texttt{aabaabbaabaa} & \texttt{aabaabbabbaa} & \texttt{aababbbaabaa} & \texttt{aababbbabbaa} \\
\addlinespace[2pt]
13 & \texttt{aabaabaabaaab} & \texttt{aabaabaabaabb} & \texttt{aabaabaababbb} & \texttt{aabaababbaaab} \\
 & \texttt{aabaababbaabb} & \texttt{aabaababbabbb} & \texttt{aabaabbbbaaab} & \texttt{aabaabbbbaabb} \\
 & \texttt{aabaabbbbabbb} & \texttt{aababbaabaaab} & \texttt{aababbaabaabb} & \texttt{aababbaababbb} \\
 & \texttt{aababbabbaaab} & \texttt{aababbabbaabb} & \texttt{aababbabbabbb} & \texttt{aababbbbbaaab} \\
 & \texttt{aababbbbbaabb} & \texttt{aababbbbbabbb} &  &  \\
\addlinespace[2pt]
14 & \texttt{aabaabaabaabab} & \texttt{aabaabaababbab} & \texttt{aabaababbaabab} & \texttt{aabaababbabbab} \\
 & \texttt{aabaabbaabaaab} & \texttt{aabaabbaabaabb} & \texttt{aabaabbaababbb} & \texttt{aabaabbabbaaab} \\
 & \texttt{aabaabbabbaabb} & \texttt{aabaabbabbabbb} & \texttt{aabaabbbbaabab} & \texttt{aabaabbbbabbab} \\
 & \texttt{aababbaabaabab} & \texttt{aababbaababbab} & \texttt{aababbabbaabab} & \texttt{aababbabbabbab} \\
 & \texttt{aababbbaabaaab} & \texttt{aababbbaabaabb} & \texttt{aababbbaababbb} & \texttt{aababbbabbaaab} \\
 & \texttt{aababbbabbaabb} & \texttt{aababbbabbabbb} & \texttt{aababbbbbaabab} & \texttt{aababbbbbabbab} \\
\addlinespace[2pt]
15 & \texttt{aabaabbaabaabab} & \texttt{aabaabbaababbab} & \texttt{aabaabbabbaabab} & \texttt{aabaabbabbabbab} \\
 & \texttt{aababbbaabaabab} & \texttt{aababbbaababbab} & \texttt{aababbbabbaabab} & \texttt{aababbbabbabbab} \\
\bottomrule
\end{tabular}
\end{center}
\end{document}